\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{24,65,103}
\usepackage[colorlinks=true,allcolors=inkblue,bookmarksnumbered,
  pdftitle={An iterated logarithm bound for ordinary and symmetric Hadamard orders},
  pdfauthor={Caden Young},
  pdfkeywords={Hadamard matrices, symmetric Hadamard matrices, complementary sequences, circle method}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ee}{\mathrm e}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\cost}{\mathcal P}
\newcommand{\T}{\mathsf T}
\newcommand{\sym}{\tau_{\mathrm{sym}}}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1}\enspace}
\allowdisplaybreaks[1]
\title[Ordinary and symmetric Hadamard orders]{An iterated logarithm bound for\\ ordinary and symmetric Hadamard orders}
\author{Caden Young}
\date{}

\begin{document}
\begin{abstract}
We prove that for every positive odd integer $q$ there is a symmetric
Hadamard matrix of order $2^e q$ with $e\le 3\log^*q+O(1)$. Here
$\log^*q$ counts the binary logarithms needed to reach a value at most
two. In particular, the gap from $x$ to the next symmetric Hadamard
order is $O(8^{\log^*x})$. For each $n$ we construct a packet in the
sense of Kolpakov of length $n$ and width $O(8^{\log^*n})$. We first
construct many lengths at small width and then use the circle method
to write the prescribed length as a sum of three products and a
correction of bounded width.
\end{abstract}
\maketitle

\section{Introduction}

A Hadamard matrix of order $n$ is a matrix $H\in\{-1,1\}^{n\times n}$
such that $H^\T H=nI_n$. Given an odd integer $q\ge1$, how many times
must we double $q$ to obtain a Hadamard order? Write $\tau(q)$ for
the least $e\ge0$ for which there is a Hadamard matrix of order
$2^e q$, and $\sym(q)$ for the corresponding minimum if we require
$H=H^\T$. Tensoring with
$H_2=\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
doubles the order and preserves symmetry. The Hadamard conjecture
would give $\tau(q)\le2$ for every odd $q$.

Write $\ell(x)=\log^*x$ for the number of binary logarithms needed
to bring $x>0$ down to two or less. We prove the following.

\begin{theorem}\label{thm}
There is an absolute constant $C$ such that for every odd $q\ge1$,
\[
               \tau(q)\le\sym(q)\le 3\ell(q)+C .
\]
\end{theorem}

Our main interest is the linear dependence on $\log^*q$. We expect
that the coefficient $3$ can be improved. We have not optimized the
additive constant.

\begin{corollary}\label{cor:gaps}
For every sufficiently large real $x$, some symmetric Hadamard order
$h$ satisfies $0<h-x\ll 8^{\ell(x)}$. In fact $[x,2x]$ contains
$\gg x/8^{\ell(x)}$ distinct symmetric Hadamard orders.
\end{corollary}

\begin{proof}
Put $D=2^{\lceil 3\ell(2x)+C\rceil}$. Every multiple of $D$ in
$[x,2x]$ is such an order, by applying Theorem~\ref{thm} to its odd
part and doubling. Since $2x\le 2^x$ for $x\ge2$, we have
$D\ll 8^{\ell(x)}=o(x)$. Take the first multiple strictly above $x$
and count the multiples in the interval.
\end{proof}

Seberry Wallis~\cite{Wallis} proved that $\tau(q)$ is finite for
every positive odd $q$. See also Jensen~\cite{Jensen} concerning
the quantitative bound in that paper.
Du and Jiang~\cite{DuJiang} constructed ordinary Hadamard matrices
with exponent $6\lfloor(\log q)/40\rfloor+10$ using complementary
sequences. For symmetric matrices Verma~\cite{Verma} gives the
explicit upper bound $2w+1$, where $w$ counts the ones in the binary
expansion of $(q-1)/2$.

Using polynomial matrices called \emph{packets},
Kolpakov~\cite[Theorem~1 and Corollary~7]{K} gives $\tau(q)=O(3^{\ell(q)})$ and
$\sym(q)\le 2^{O(3^{\ell(q)})}$. Kline~\cite[Theorem~1]{Kline}
obtains $\tau(q)=O(2^{\ell(q)})$ assuming the generalized Riemann
hypothesis for Dirichlet $L$-functions. Volume~II of
\cite{Siora} proposes the same ordinary bound without that
hypothesis. Volume~VI gives a direct passage from packets to
symmetric matrices. We include the algebraic proof of that
transfer in Section~\ref{sec:sym} and use no analytic estimate from
these works.

\subsection{The cost of a sum}
A packet has a length and a width. A packet of length $a$ and width
$k$ gives a Hadamard matrix of order $ka$. Two packets of lengths $a,b$
and width $k$ give a packet of length $2ab$ at width $k$, while
the usual construction of length $2a+b$ has width $2k^2$. Thus
each time we express an integer as a sum of three products, we
may have to triple the logarithm of the width. The lower bound
in \cite[Section~5]{Kline} applies to recursive decompositions
that charge for each summand in this way.

We begin by asking how many lengths we can realize at a given width.
For a suitable class of packets we can pass from length $a$ to
length $4a+1$ at twice the width and stay in the same class. Between
successive applications of this operation we can take arbitrarily
many products at no further increase in width.

To prescribe the length we use three summands, each contributing at
most $\ell(q)+O(1)$ to the logarithm of the width. The products
introduce powers of two, so we must also match the low binary digits
of $q$. We arrange for the third summand to do both jobs. This is
where the coefficient three enters the proof.

Throughout, $\log$ denotes the binary logarithm and $\ln$ the natural
logarithm. We write $F\ll G$ for $F=O(G)$.

\section{Packets and the two matrix constructions}\label{sec:algebra}

For a polynomial matrix $V$ put $V^*(z)=V(z^{-1})^{\T}$.
Split the indices of a $k$-by-$k$ matrix into two equal color classes,
where $k\ge2$ is a power of two. A \emph{packet} of length $a$ and width
$k$ is a real polynomial matrix
\[
    V(z)=\sum_{i=0}^{a-1}V_i z^i,\qquad V^*V=2aI_k,
\]
in which each of the four color blocks $V_i^{\alpha\beta}$ is a
signed permutation matrix. Thus each row and column contains one sign
of each color and zeros elsewhere. The polynomial identity encodes
orthogonality at every nonzero shift, since the coefficient of $z^h$
for $1\le h<a$ is $\sum_{i=0}^{a-1-h}V_i^\T V_{i+h}=0$.
It also gives $VV^*=2aI_k$
by inversion over $\R(z)$.

\begin{theorem}[Exact lengths]\label{thm:exact}
There is an absolute constant $C_1$ such that for every integer
$n\ge1$ there is a packet of length exactly $n$ and width $2^w$ with
\[
                            w\le 3\ell(n)+C_1 .
\]
\end{theorem}

We first explain how this statement implies Theorem~\ref{thm}.
The proof of Theorem~\ref{thm:exact} begins in Section~\ref{sec:short}.

\subsection{The ordinary operations}

We recall Kolpakov's constructions~\cite[Lemmas 4 and 5]{K}. The matrix $H_2$ is
a length-one packet. Direct sums of copies raise the width to any
larger power of two. We can match the colorings by permuting indices.

\step{Conversion to a Hadamard matrix.}
Let $D$ be the direct sum of two Walsh matrices of order $k/2$, one
on each color. A Walsh matrix of order $2^j$ is $H_2^{\otimes j}$,
with order one allowed. Every coefficient $B_i$ of $B=VD$ has all
entries $\pm1$, since the two selected rows of $D$ have disjoint
supports covering all columns. Also $B^*B=kaI_k$. If $S$ is the cyclic
shift of order $a$, then
\[
                   \sum_{i=0}^{a-1} B_i\otimes S^i
\]
is a sign matrix because the $S^i$ partition the positions of an
$a$-by-$a$ matrix. Its Gram matrix is $kaI_{ka}$ since $S^\T=S^{-1}$.

\step{Product.}
Write $D(z)=\operatorname{diag}(1,z)$ on the color bit, with identity
on the other indices. Given packets $V,U$ of lengths $a,b$ at a common
width, form
\[
                         V(z^{2b})D(z^b)U(z).
\]
Its Gram matrix is $4abI$. Every degree occurs uniquely as
$2bi+bc+j$ with $0\le i<a$, $c\in\{0,1\}$, $0\le j<b$.
The block of colors $\alpha,\beta$ there is
$V_i^{\alpha c}U_j^{c\beta}$, a signed permutation. This proves the
product rule. Taking $b=1$ doubles the length at fixed width.

\step{Insertion.}
Now allow widths $k,l$ respectively. Put $n=2a+b$, let $C$ be a
length-one packet at width $k$, and define
\[
 A=(C D(z^{a+b})V(z))\otimes I_l,\qquad B=I_k\otimes z^aU(z),
 \qquad M^\#=z^{n-1}M^*.
\]
The matrix
\[
                  \begin{pmatrix}A&B\\-B^\#&A^\#\end{pmatrix}
\]
has Gram matrix $(4a+2b)I$. The cross terms vanish because the two
tensor factors commute even after taking adjoints. At degrees
$0,\ldots,a-1$ and $a+b,\ldots,n-1$ only the diagonal blocks occur,
with the same intermediate-color selection as in the product.
The off-diagonal blocks fill the intervening $b$ degrees. Color an
index by the sum modulo two of its two tensor colors, ignoring the
outer block bit. At every degree the active factor supplies exactly
one sign of each color in each row and column. This gives length $2a+b$
at width $2kl$.

We call $\log k$ the \emph{log-width} of a packet of width $k$.
The operations $a\mapsto2a$ and $a\mapsto2a+1$ now give an exact
packet for every positive integer of $d$ bits at log-width at most
$2d+1$ by reading the binary expansion from the leading bit.

\subsection{The symmetric construction}\label{sec:sym}

\begin{lemma}[{\cite[Vol.~VI, Theorem~A]{Siora}}]\label{lem:sym}
A packet of length $a$ and width $k$ gives a symmetric Hadamard matrix
of order $8k(2a+1)$.
\end{lemma}

\begin{proof}
We give the transfer in block form. The aim is to place a sign
polynomial on the $a$ positive shifts of a cycle of length $2a+1$,
its adjoint on the negative shifts, and a symmetric sign matrix at
zero. To control the square, we arrange that the polynomial squares
to zero and anticommutes with the constant matrix.

\step{Two ways to fill the zeros.}
Let $V$ be the packet, $W=H_2^{\otimes\log(k/2)}$ the Walsh matrix
of order $k/2$, and $d=2k$. Set
\[
 U=I_2\otimes V,\qquad T=H_2\otimes I_k,\qquad
 Z=\operatorname{diag}(I_k,-I_k).
\]
Order the indices by copy, color, then position within the color
class. Define
\[
 D=\begin{pmatrix}
 1&0&0&1\\
 0&1&1&0\\
 0&1&-1&0\\
 1&0&0&-1
 \end{pmatrix}\otimes W,\qquad
 G=DT,\qquad H=ZG.
\]
Then $D^\T=D$, $D^2=kI_d$, and $GG^\T=HH^\T=dI_d$.
Indeed
\[
 H=\begin{pmatrix}
 1&1&1&-1\\
 1&1&-1&1\\
 1&-1&-1&-1\\
 -1&1&-1&-1
 \end{pmatrix}\otimes W,
\]
so $H$ is symmetric and both $G$ and $H$ are sign matrices.

Put $A=UD$ and $B=ZDU$. In each coefficient of $U$ the two
nonzeros of a row belong to the same copy and have different colors.
The corresponding rows of $D$ have complementary supports. The
column condition gives the analogous assertion for left multiplication.
Thus every coefficient of $A$ and of $B$ is a sign matrix.
Both satisfy $AA^*=BB^*=adI_d$. Since $T$ acts only on the copy
index, $TU=UT$, and hence
\[
      HAG=ZDTUD^2T=dZDU=dB.
\]
In particular $HA=BG^\T$ and $HB=AG$.

\step{A square-zero polynomial.}
Define the $2d$-by-$2d$ matrices
\[
 M=\begin{pmatrix}H&0\\0&-H\end{pmatrix},\qquad
 R=\begin{pmatrix}0&G\\G^\T&0\end{pmatrix},\qquad
 P=\begin{pmatrix} A&-B\\ A&B\end{pmatrix}.
\]
The preceding identities give $MP=-PR$ and
$PP^*=P^*P=2adI_{2d}$. Also $M^2=R^2=dI_{2d}$.
Now set
\[
 E=\begin{pmatrix}M+R&R-M\\R-M&M+R\end{pmatrix},
 \qquad
 Y=\begin{pmatrix}P&P\\-P&-P\end{pmatrix}.
\]
The supports of $M$ and $R$ partition the square, so $E$ is a
symmetric sign matrix and every coefficient of $Y$ is a sign matrix.
In the orthonormal coordinates $(x+y,x-y)/\sqrt2$, these two matrices
become
\[
 \begin{pmatrix}2R&0\\0&2M\end{pmatrix},
 \qquad
 \begin{pmatrix}0&0\\2P&0\end{pmatrix}.
\]
It follows that
\[
 E^2=4dI,\qquad EY+YE=0,\qquad Y^2=0,\qquad
 YY^*+Y^*Y=8adI .
\]

\step{Closing the cycle.}
The Laurent polynomial $S=E+zY+(zY)^*$ satisfies $S^*=S$ and
$S^2=4d(2a+1)I$. Modulo $z^{2a+1}-1$ the three terms occupy,
respectively, the degrees $0$, $1,\ldots,a$ and $a+1,\ldots,2a$.
Substitute the cyclic shift of order $2a+1$ for $z$. Its transpose
is its inverse, and its powers partition the square. The result is a
symmetric sign matrix of the required order.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm} from Theorem~\ref{thm:exact}]
Taking $n=q$ in Theorem~\ref{thm:exact} and using the ordinary
conversion gives $\tau(q)\le 3\ell(q)+C_1$. For $q>1$, take instead
$n=(q-1)/2$. Lemma~\ref{lem:sym} gives a symmetric Hadamard matrix of
order $2^{w+3}q$, where $w\le 3\ell((q-1)/2)+C_1$. Since $\ell$ is
nondecreasing, this proves the assertion with $C=C_1+3$. For $q=1$
use the one-entry matrix.
\end{proof}

\section{Reducing exact length to two arithmetic lemmas}\label{sec:short}

The product of $j$ packets of lengths $a_1,\ldots,a_j$ at a common
width has length $2^{j-1}a_1\cdots a_j$. We keep track of these
extra powers of two separately from the width.

For integers $x,w\ge1$ and $e\ge0$, write $x\in\cost(w,e)$ if there
is a packet of width $2^w$ and length $2^e x$. We call $e$ the
\emph{excess}. Either $w$ or $e$ may be increased
by the operations in Section~\ref{sec:algebra}. If $x\in\cost(u,e)$
and $y\in\cost(v,f)$, the product and insertion rules give
\begin{align*}
 xy&\in\cost(\max\{u,v\},e+f+1),\\
 2x+y&\in\cost(u+v+1,e)\qquad\text{when } e=f.
\end{align*}
Consequently a sum of $h$ terms has log-width at most
$\sum_i w_i+h-1$ and excess at most $1+\max_i e_i$. In fact we
can equalize the excesses, double the first length and successively
insert each remaining length around the previous result. We will
also use the following two special cases of insertion.
\begin{equation}\label{eq:shift}
 x\in\cost(w,e),\quad j\ge1
 \quad\Longrightarrow\quad
 \begin{cases}
  1+2^j x\in\cost(w+2,e),\\
  1+2^j x\in\cost(w+2,0)&\text{if }e<j .
 \end{cases}
\end{equation}
For the first assertion use exterior length $2^{e+j-1}x$ and central
length $2^e$. For the second,
double to length $2^{j-1}x$ and use central length one.

To simplify the notation, $x\in\cost(W(t),e)$ means that some
log-width $w\le\ell(t)+O(1)$ works with excess at most $e$.
We use $W(t)$ only in upper bounds. The additive constants are uniform
in the size parameters and may change from line to line.
Set $\bits(n)=1+\lfloor\log n\rfloor$ and $\eps=10^{-14}$.

The first lemma gives a small representative of an odd residue
modulo a power of two. The second uses this representative as a
coefficient in an additive representation.

\begin{lemma}[Matching the low bits]\label{lem:low}
For every odd $q$ and integer $r\ge1$ there is a positive integer
$b\in\cost(W(r),O(1))$ such that
\[
 b\equiv q\pmod{2^r},\qquad
 b\le 2^{20002r},\qquad \sum_{p\mid b}p^{-0.65}=O(1),
\]
where $p$ runs over distinct primes.
\end{lemma}

\begin{lemma}[Three summands]\label{lem:three}
Fix $C_0>0$. Let $m$ be a sufficiently large integer, choose a power of two $N$
with $16\le m/N<32$, and put $X=N^{1/4}$. For every integer
$1\le b\le X^{0.001}$ with $\sum_{p\mid b}p^{-0.65}\le C_0$, we can write
\[
                 m=Z_1+Z_2+bZ_3+K.
\]
Here $K\in\cost(O(1),0)$, and for $t=\bits(m)$ we have
$Z_i\in\cost(W(t),e_i)$ with $e_i\le 8\eps t+o(t)$.
The bounds are uniform for fixed $C_0$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:exact} assuming Lemmas~\ref{lem:low} and~\ref{lem:three}]
First take an odd $q$ with $s=\bits(q)$ large. Put $r=\lfloor s/10^9\rfloor$.
Choose $b$ by Lemma~\ref{lem:low}. Then $b<q$ and
$m=(q-b)/2^r$ has $s-r+O(1)$ bits. Take $C_0$ to be an absolute
upper bound for the prime sum in Lemma~\ref{lem:low}. With $X$ as in
Lemma~\ref{lem:three}, we have
\[
 \log X=(s-r)/4+O(1),\qquad
 \log b\le 20002r<0.001\log X.
\]
Applying that lemma and collecting the two occurrences of $b$ gives
\begin{equation}\label{eq:identity}
 q=2^r Z_1+2^r Z_2+b(1+2^r Z_3)+2^r K.
\end{equation}
Since $8\eps<10^{-9}$, each $e_i<r$ for large $s$. Thus we can double
to the exact lengths $2^r Z_1$, $2^r Z_2$ and $2^{r-1}Z_3$.
Inserting the last around a packet of length one gives $1+2^rZ_3$
exactly at log-width $W(s)$. Multiplication by $b$ keeps this
log-width and adds only bounded excess. The point of
\eqref{eq:identity} is that $b$ and $1+2^rZ_3$ share a common width.

The last term $2^r K$ in \eqref{eq:identity} has bounded log-width.
The sum rule gives $q\in\cost(3\ell(s)+O(1),O(1))$. Since
$s\le q$, the log-width here is at most $3\ell(q)+O(1)$.

\step{Removing the bounded excess.}
By binary expansion we may cover the finitely many small odd inputs
at bounded width. Doubling the length extends the result to even
inputs. Thus for some fixed integer $E\ge0$ and every $x\ge1$ we can
form the length $2^E x$ at log-width at most $3\ell(x)+O(1)$.
For the desired exact length $n$ write
\[
            n=2^{E+1}x+y,\qquad x\ge0,\quad 1\le y\le2^{E+1}.
\]
The finitely many possibilities for $y$ have exact packets at bounded
width. If $x>0$, insert length $2^E x$ around length $y$. The
result has length $n$ and log-width at most $3\ell(n)+O(1)$.
If $x=0$, the packet for $y$ suffices.
\end{proof}

Section~\ref{sec:supply} builds a distribution on attainable integers
in which no single value has much probability. Section~\ref{sec:joint}
then controls both the residue and the size of a random integer.
We use this twice, first to match binary digits in
Section~\ref{sec:low}, then to count representations of $m$ in
Sections~\ref{sec:fourier} and~\ref{sec:three}. The condition on
the prime divisors of $b$ bounds the contribution of denominators
sharing factors with $b$ in the last counting step.

\section{Many attainable integers at small width}\label{sec:supply}

\subsection{A reusable insertion at twice the width}

Doubling a length $a$ and inserting it around a packet of length one
gives length $4a+1$ at four times the width. We can reduce this
factor to two by keeping track of a pairing within each color.
For $k\ge4$, label indices $(b,p,r)$ with two bits $b,p$ and
$1\le r\le k/4$. The color is $b$. Call a packet \emph{paired} if
each color block permutes the pairs indexed by $r$, acting within
each pair by a signed permutation of the bit $p$. Two direct copies
of any packet are paired by using the copy bit for $p$. Further
copies preserve pairing. So does the product, by the block formula above.

\begin{lemma}\label{lem:paired}
A paired packet of length $a$ and width $k$ gives a paired packet
of length $4a+1$ and width $2k$.
\end{lemma}

\begin{proof}
Write $H_b,H_p$ for $H_2$ acting on the indicated bit and put $C=H_p$.
For this proof set $M^\#=z^{4a}M^*$. Define
\[
 E=H_b D(z^{2a+1})V(z^2)D(z)H_b,\qquad
 F=\tfrac12 CE^\# C,\qquad
 Z=\begin{pmatrix}E&z^{2a}C\\-z^{2a}C&F\end{pmatrix}.
\]
Since $H_b^2=C^2=2I$ and $D^*D=I$, we have
$E^*E=EE^*=F^*F=8aI$. The off-diagonal Gram block is
$z^{2a}E^*C-z^{-2a}CF=0$, so $Z^*Z=2(4a+1)I$.

Let $u_\alpha$ be column $\alpha$ of $H_2$. At degree
$(2a+1)\alpha+2i+\beta$ the coefficient of $E$ is
\[
            (u_\alpha u_\beta^{\T})\otimes V_i^{\alpha\beta}.
\]
These degrees cover $0,\ldots,4a$ exactly once except for the midpoint
$2a$. For every $2$-by-$2$ signed permutation matrix $T$, $H_2TH_2/2$ is
again a signed permutation. Indeed, conjugation by $H_2/\sqrt2$
interchanges the swap and $\operatorname{diag}(1,-1)$, which generate
all such $T$. Applying this on each pair proves integrality for $F$,
with the same form of support as in $E$.

Let $t$ be the outer block bit of $Z$. Relabel both axes by
\[
             (t,b,p,r)\longmapsto (b\oplus p,\ p,\ (t,r)),
\]
where $\oplus$ is addition modulo two. Fix new colors $c,c'$.
Away from the midpoint, $(t,r)$ determines a unique pair $(t,r')$,
the old signed permutation selects $p'$ from $p$, and
$b'=c'\oplus p'$ is forced. At the midpoint, $t$ flips and $b,r$
stay fixed. The two possible $p'$ occur in $C$, and exactly one
satisfies $p'=p\oplus c\oplus c'$. Thus every new color block
permutes pairs as required.
\end{proof}

\subsection{A distribution on attainable lengths}

For example, two copies of $H_2$ give a paired packet of length one
and width four. Two applications of Lemma~\ref{lem:paired} give
lengths $5$ and $21$ at widths $8$ and $16$. Multiplying two packets
of length $5$ gives length $50$ at width $8$, so the same lemma
also gives length $201$ at width $16$.

For an integer-valued random variable $Y$, its largest atom is
$\max_y\Pr(Y=y)$. A small largest atom guarantees many distinct
possible values. We will need this even after multiplying a large
number of independent factors.

\begin{lemma}\label{lem:supply}
For all integers $1\le s\le t$ there is a random
integer $Y$ in $[1,2^s]$ such that
\[
 \max_y\Pr(Y=y)\le 2^{-(1-\eps)s}.
\]
Every value in its support has a paired packet of log-width at most
$W(t)$ and excess at most $\eps s$.
\end{lemma}

\begin{proof}
Use the uniform law on $\{1,\ldots,2^s\}$ for each $s$ up to a sufficiently large fixed
threshold $T_0$. A common finite width suffices for exact paired
packets by binary expansion and duplication. Extend the threshold by
\[
               T\longmapsto T'=\lfloor T\,2^{T^{1/4}}\rfloor
\]
and keep all old laws. At a step write $\delta$ for the current
upper bound on the loss in the atom exponent, so the old bound at
size $v$ is $2^{-(1-\delta)v}$. Initially $\delta=0$. We will show
that the increases sum to at most $\eps$.

Fix $T<s\le T'$. Put $k=\lceil s/T\rceil$ and divide $s$ into $k$
integer parts as equally as possible. Each part $u$ lies between
$T/2-1$ and $T$. We first construct an odd factor $Y_u\le 2^u$ for
each part, using independent samples even for equal parts.

\step{Making a factor exact.}
Take two independent old samples at each size $r=1,2,4,\ldots$ up to
and including the first power of two at least $8\sqrt T$.
Let $D=O(\sqrt T)$ be the sum of these sizes with repetitions, and
$h=O(\log T)$ the number of samples. Write $P$ for the threshold
preceding $T$, with $1/P=0$ at the initial step. Set
\[
           E=\lceil u/P\rceil+D+h,\qquad v=u-D-E-3.
\]
Take one more independent old sample of size $v$ and let $M$ be
the product of all $h+1$ samples. For large $T_0$, $v\ge T/3$.
When $P$ is finite, $P=o(T)$ and $v>P$, so the last sample comes
from the preceding step. Inductively its excess is at most $v/P$, as verified
below for each new step. At the initial step it is zero.
The other samples have total excess at most $D$, and the product adds
$h$. We can therefore double to length $2^E M$.

Lemma~\ref{lem:paired} gives the exact length
\[
                    Y_u=1+2^{E+2}M\le 2^u
\]
with just one more bit of log-width. The shift $E$ was fixed before
sampling. Conditional on the smaller samples, the map from the last
sample to $Y_u$ is injective. Consequently
\begin{equation}\label{eq:atom}
 \max_y\Pr(Y_u=y)\le 2^{-(1-\delta)u+O(\sqrt T+u/P)}.
\end{equation}

\step{Controlling the number of distinct prime factors.}
Write $\omega(n)$ for this number. We claim that
$\E\omega(Y_u)\ll\sqrt T$. Primes greater than $2^{\sqrt T}$ contribute
at most $\sqrt T$ since $Y_u\le2^T$. For the rest, group the odd primes
in bands $B\le p<2B$ with $B$ a power of two. Choose the two samples
of a common size $2\log(2B)\le r<4\log(2B)$. Let $N=2^r$, let $\mu$
be their common law, and let $\mu_p$ be its reduction modulo $p$.

Write $\ee(x)=\exp(2\pi i x)$ and $f(\theta)=\sum_n\mu(n)\ee(n\theta)$.
By finite Fourier orthogonality,
\begin{align}
 \sum_{B\le p<2B}\sum_{a\bmod p}|\mu_p(a)-1/p|^2
 &=\sum_{B\le p<2B}\frac1p\sum_{j=1}^{p-1}|f(j/p)|^2 \notag\\
 &\ll B^{-1}N\sum_n\mu(n)^2
 \le B^{-1}N^\delta\ll 1. \label{eq:band}
\end{align}
Indeed the fractions are separated on the circle by at least
$1/(4B^2)\ge1/N$. On each disjoint interval of length $1/N$ centered
at such a fraction, the central value of $|f|^2$ is at most its average
plus the integral of $2|ff'|$. Sum and apply Cauchy--Schwarz and
Parseval, using $\|f'\|_2\le 2\pi N\|f\|_2$. The last estimate in
\eqref{eq:band} uses $N\le (2B)^4$ and $\delta\le\eps$.

Given all other samples, $p\mid Y_u$ is impossible or requires the
product of these two samples to equal a fixed nonzero residue $a$.
Its probability is at most $\sum_x\mu_p(x)^2$ by Cauchy--Schwarz
applied to the permutation $x\mapsto a/x$ on nonzero residues.
Since $\sum_{B\le p<2B}1/p\le1$, \eqref{eq:band} gives $O(1)$
expected prime divisors per band. There are $O(\sqrt T)$ bands.
By Markov's inequality we can condition each factor independently on
$\omega(Y_u)\le C\sqrt T$ for a fixed $C$, increasing its atom bound
by at most a factor of two.

\step{Multiplying the factors.}
The product of the $k$ conditioned factors has excess
$k-1\le s/T$, as promised, and uses their common width. For any fixed
product at most $2^s$, there are at most $s$ distinct primes to
choose from and every exponent is at most $s$. Each factor is
specified by at most $C\sqrt T$ prime-exponent pairs. Thus the number
of possible ordered tuples giving the product is at most
\[
 (s+1)^{O(k\sqrt T)}=2^{O(sT^{-1/4})},
\]
since $k\le2s/T$ and $\log(s+1)=O(T^{1/4})$. Multiplying
\eqref{eq:atom} over the parts and counting these tuples bounds
the largest atom by
\[
                 2^{-(1-\delta)s+O(s(T^{-1/4}+1/P))}.
\]
The implied constant is absolute as long as $\delta\le\eps$. Since
the thresholds at least double, the sum of $T^{-1/4}+1/P$ over all
steps is $O(T_0^{-1/4})$. Choose $T_0$ large enough that the total
increase in $\delta$ is less than $\eps$ and $1/T_0\le\eps$.
This closes the induction on both the largest atom and the excess.

Finally $(T')^{1/5}\ge 2^{T^{1/5}}$ for large $T$. Thus the iterated
logarithm of the fifth root increases by at least one per step.
The last threshold before reaching $t$ is below $t$, so there are
at most $\ell(t)+O(1)$ steps. Each costs one bit of log-width.
\end{proof}

\section{Controlling size and residue together}\label{sec:joint}

The largest atom alone gives little information about a short interval
or a residue class. We build a product with factors at successively
larger scales. For a given interval and modulus we can then vary one
factor at the appropriate scale while holding the others fixed.

\begin{lemma}\label{lem:joint}
For all sufficiently large real $X$, put $t=\lfloor\log X\rfloor$.
There is a random odd integer $A$ with
\begin{equation}\label{eq:global}
 \begin{gathered}
 X/12\le A\le X,\qquad \max_a\Pr(A=a)\le X^{-1+0.0001},\\
 A\in\cost(W(t),e_A),\qquad e_A\le2\eps t+o(t)
 \end{gathered}
\end{equation}
on its support. For every integer $d$ and real $L$ with
$1\le d,L\le X^{0.01}$, every residue $a$ and every interval $J$ of
length $1/L$,
\begin{equation}\label{eq:joint}
  \Pr\big(A\equiv a\pmod d,\ \ln(A/X)\in J\big)\ll(dL)^{-0.97}.
\end{equation}
\end{lemma}

\begin{proof}
\step{Avoiding small primes.}
For every odd prime $p\le 2^t$ we first construct a multiple $b_p$
of $p$ with log-width $W(t)$ and with both $\bits(b_p)$ and the
excess bounded by $O(\log p)$.
For large $p$, take the support $S$ in Lemma~\ref{lem:supply} at
$s=\lfloor\log p\rfloor$. Its elements are distinct nonzero residues
modulo $p$ and $h=|S|\ge 2^{(1-\eps)s}\ge p^{0.99}$.

In the plane over $\Z/p\Z$ take the $h^2$ points $(a^{-1},c)$ and
the $h^2$ distinct lines $b^{-1}x+4dy=-2$ for $a,b,c,d\in S$.
If $n_\lambda$ counts these points on a line $\lambda$, then
\[
       \sum_{\lambda\ \mathrm{all\ lines}}
        (n_\lambda-h^2/p)^2=ph^2-h^4/p.
\]
Indeed there are $p(p+1)$ lines, every point lies on $p+1$ lines,
and any two distinct points share one line. Cauchy--Schwarz gives
$h^4/p+O(\sqrt p\,h^2)>0$ incidences on the chosen lines. For one
such incidence, multiplication by $ab$ gives
\[
                       b_p=1+2ab(1+2cd)\equiv0\pmod p.
\]
The product rule and \eqref{eq:shift} give the asserted bounds.
Use $b_p=p$ for the finitely many small primes. It follows that
\[
                 P_i=\prod_{3\le p\le i^{1000}} b_p
\]
has log-width $W(t)$ and bit size and excess $O(i^{2002})$ whenever
$i^{1000}\le2^t$. All products indexed by $p$ are over primes.

\step{Factors at several scales.}
Choose a sufficiently large fixed $i_0$. Use indices $i_0\le i\le I$
with $s_i=2^i$ and $2^I\le t/8<2^{I+1}$. We will add one final index
$I+1$ of size $s_{I+1}\in[t/2,t]$. For any of these indices write
$s=s_i$, let $\mathcal R$ be the powers of two from $1$ through $s/8$,
and put
\[
       r_*=s-\lceil\log P_i\rceil-3-\sum_{r\in\mathcal R}r\ge s/2.
\]
Here $i^{2002}=o(2^i)$ and $\sum_{r\in\mathcal R}r\le s/4$.

For each $r\in\mathcal R\cup\{r_*\}$ independently take
$a_r=2^{r-1}+x$, with $x$ from Lemma~\ref{lem:supply} at size $r-1$,
using $a_1=1$. These inputs lie in $[2^{r-1},2^r]$, have largest
atom $O(2^{-(1-\eps)r})$, and cost at most $W(t)$ in log-width and
$\eps r+O(1)$ in excess. The added power of two has bounded log-width.
Set
\[
 M=P_i a_{r_*}\prod_{r\in\mathcal R}a_r,
 \qquad 2^{s-O(i)}\le M\le 2^{s-3}.
\]
Partition this range into $O(i^3)$ intervals of endpoint ratio at
most $1+i^{-2}$. Condition on a most probable interval, so any
event probability increases by at most $O(i^3)$. With $M_{\max}$
the largest possible value there, choose the largest integer $u$
with $2^u M_{\max}\le2^s-1$. Then $1\le u=O(i)$ and
\[
              Y_i=1+2^u M
\]
has maximum in $(2^{s-1},2^s]$ and ratio of maximum to minimum at
most $1+i^{-2}$. It is odd and coprime to every prime $\le i^{1000}$.
By \eqref{eq:shift} it has log-width $W(t)$ and excess at most
$\eps s+O(i^{2002})$. Indeed, to form the product $M$ we need
only the maximum of the log-widths of its factors. Forming $Y_i$
then costs two more bits of log-width.

Let $M_0$ be the maximum of the product over the first $I-i_0+1$
indices. Set $s_{I+1}=\lfloor\log(X/M_0)\rfloor$, which is in the
stated range since $\sum_{i\le I}2^i\le t/4$. Construct this last
factor by the same procedure. The choices of intervals, shifts $u$
and final size $s_{I+1}$ depend only on the distributions. Hence
we can sample the conditioned $Y_i$ independently. Put $A=\prod_iY_i$.
Its maximum belongs to
$(X/4,X]$, and the ratio of extremes is at most
$\prod_{i\ge i_0}(1+i^{-2})<2$. Also $\sum_i s_i=t+O(\log t)$,
since the largest possible value of each $Y_i$ exceeds $2^{s_i-1}$.
As $\sum_{i\le I+1}i^{2002}=O((\log t)^{2003})=o(t)$, the product
rule gives the excess bound in \eqref{eq:global}.

\step{Atoms and divisibility.}
An integer at most $2^s$ has at most $2^{o(s)}$ ordered factorizations
into $O(\log s)$ positive factors. For primes up to $\sqrt s$ there
are at most $(1+s)^{O(\sqrt s\log s)}$ exponent choices. Each of
the remaining at most $2s/\log s$ prime factors, counted with
multiplicity, has $O(\log s)$ possible destinations. Taking two factors
shows that the number $\mathrm d(n)$ of positive divisors of $n$ is
$n^{o(1)}$.

For given $Y_i$, the value of $M$ is fixed. Applying the factorization
bound to $M/P_i$ and including the conditioning loss gives
\begin{equation}\label{eq:factor}
           \max_y\Pr(Y_i=y)\le 2^{-(1-\eps)s_i+o(s_i)} .
\end{equation}
In detail, before conditioning, a particular tuple has probability
at most $2^{-(1-\eps)(s_i-\lceil\log P_i\rceil-3)+O(i)}$.
The factorization count and the $O(i^3)$ conditioning loss give
an error in the exponent of \eqref{eq:factor} of at most
\[
 O\left(i^{2002}+s_i\frac{\log\log s_i}{\log s_i}\right).
\]
This is $o(s_i)$ uniformly in $t$ as $i$ increases. These errors
sum to $o(t)$, since $\sum_i s_i=t+O(\log t)$ and the contribution
of any fixed initial segment is bounded. Applying the factorization
count once more to $A$ gives largest atom at most
$2^{-(1-\eps)t+o(t)}$, as required in \eqref{eq:global}.

For every positive integer $d$ we claim
\begin{equation}\label{eq:div}
                        \Pr(d\mid Y_i)\ll d^{-0.995}.
\end{equation}
For a possible divisor $d>1$ we have $d>i^{1000}$. If
$\log d\le s_i/16$, select $r\in\mathcal R$ between $\log d$ and
$2\log d$. Keep the chosen $u$ fixed and return to the independent
inputs before conditioning on the interval. Fix all inputs except
$a_r$. The congruence $1+2^uM\equiv0$
modulo $d$ either is impossible or fixes one residue of $a_r$.
Including the conditioning loss bounds the probability by
\[
    O\big(i^3(1+2^r/d)2^{-(1-\eps)r}\big)
       \ll i^3 d^{-1+2\eps}\ll d^{-0.995}.
\]
If $s_i/16<\log d\le s_i$, use \eqref{eq:factor} on at most
$1+2^{s_i}/d$ possible values. Larger divisors are impossible.

\step{The joint estimate.}
For any subproduct $B$ of the $Y_i$ we have, with $\lambda=0.98$,
\begin{equation}\label{eq:gcd}
                      \E\gcd(B,d)^\lambda\ll d^{0.002}.
\end{equation}
Indeed $\gcd(B,d)$ is at most the product of the separate gcds.
For each factor sum $h^\lambda\Pr(h\mid Y_i)$ over $h\mid d$,
using \eqref{eq:div} for $h>1$. By independence the expectation is
bounded by
\[
 \prod_i\left[1+C\left(
  \prod_{\substack{p\mid d\\p>i^{1000}}}(1-p^{-0.015})^{-1}-1\right)\right].
\]
Take $C\ge1$. Since $1+C(x-1)\le x^C$ for $x\ge1$ and each prime
occurs at most $p^{0.001}$ times, the logarithm is
$O(\sum_{p\mid d}p^{-0.014})\le 0.002\log d+O(1)$, by separating
off a fixed finite set of small primes.

For sufficiently large $dL$, choose $i_0\le i\le I$ with $s_i$ between
$\log(dL)$ and $2\log(dL)$. This is possible since $2^I>t/16$ and
$dL\le X^{0.02}$. Hold $B=A/Y_i$ fixed and put $g=\gcd(B,d)$.
The congruence in \eqref{eq:joint} selects at most one class modulo
$d/g$ for $Y_i$, and the interval restricts it to a range of length
$O(2^{s_i}/L)$. There are at most $1+O(2^{s_i}g/(dL))$ choices
for $Y_i$. Since $dL\le 2^{s_i}\le(dL)^2$, \eqref{eq:factor}
bounds the conditional probability by
\[
 \ll \min\left\{1,\ \frac{g}{dL}2^{\eps s_i+o(s_i)}\right\}
 \le \min\left\{1,\ (dL)^{0.002}\frac{g}{dL}\right\}.
\]
Raise the second argument of the last minimum to the power $0.98$
to obtain an upper bound, then average using
\eqref{eq:gcd}. Since $0.998\cdot0.98-0.002>0.97$, this proves
\eqref{eq:joint}. Bounded $dL$ is covered by increasing the constant.
\end{proof}

\section{Matching the low binary digits}\label{sec:low}

\begin{proof}[Proof of Lemma~\ref{lem:low}]
We first allow excess $r/4$. We then reduce it to a constant by
correcting successively longer blocks of bits with exact factors.
The last step controls the prime divisors of the representative.

\step{A representative with excess at most $r/4$.}
Take independent copies $A,B$ from Lemma~\ref{lem:joint} with
$X=2^{100r}$ and put $V=1+2AB$. A multiplicative character $\chi$
is a homomorphism from the group of odd residues modulo $2^r$ to
the complex unit circle. Its conductor is the least
$2^j$ through which it factors. If $d=2^j$ with $3\le j\le r$ is
the conductor, we claim
\begin{equation}\label{eq:character}
                       |\E\chi(V)|\ll d^{-0.47}.
\end{equation}
Work modulo $d$. Let $T_{a,y}=\chi(1+2ay)$ for odd $a,y$.
The inner product of rows $a,b$ is
\[
 \sum_{y\ {\rm odd}}\chi\left(1+\frac{2(a-b)y}{1+2by}\right)
    =\sum_{u\ {\rm odd}}\chi(1+2(a-b)u),
\]
because $y\mapsto y/(1+2by)$ has inverse $u\mapsto u/(1-2bu)$.
If $a-b$ has 2-adic valuation $h\le j-3$, the arguments in the last
sum run uniformly through a single class modulo $2^{h+2}$.
Multiplication by $1+2^{j-1}$ preserves this class, and
$\chi(1+2^{j-1})\ne1$ by minimality of the conductor. The sum is
therefore zero. A nonzero entry requires $a\equiv b\bmod 2^{j-2}$.
Each row of $T\overline T^{\T}$ has at most four such entries, each of size at
most $d$, so the Euclidean operator norm satisfies $\|T\|\le2\sqrt d$.

With $L=1$, \eqref{eq:joint} and a bounded cover of $[-\ln12,0]$
show that every residue of $A$ modulo $d$ has probability $O(d^{-0.97})$.
Thus the probability vector has squared Euclidean norm $O(d^{-0.97})$,
and similarly for $B$. Applying the operator bound proves
\eqref{eq:character}.

Multiply four independent copies of $V$ by an independent uniform
odd number below $2^{j_0}$. Every nonprincipal character of conductor
at most $2^{j_0}$ has mean zero on this product. Choose $j_0$ large
enough that the remaining means have absolute sum bounded by
\[
                    \sum_{j>j_0}2^j(C2^{-0.47j})^4<1.
\]
By character orthogonality, the probability of any particular odd
residue, multiplied by the number of odd residues, is the principal
term $1$ plus an error of modulus less than one. Every odd residue
therefore occurs. By \eqref{eq:global}, \eqref{eq:shift} and the product
rule, the integer obtained has at most $800r+O(1)$ bits, log-width
$W(r)$ and excess at most $1600\eps r+o(r)$. Here
$\ell(100r)\le\ell(r)+O(1)$. Thus we have representatives at most
$2^{2000r}$ with excess at most $r/4$ for large $r$.
For bounded $r$ use the least positive representatives exactly,
increasing the absolute width constant.

\step{Two improvements by multiplication.}
Suppose we have representatives modulo $2^k$ of size at most $2^{Hk}$
and excess at most $G(k)$ at log-width $W(k)$ for all $k$.
Start with $P=1$, which matches $q$ in one bit. If $P$ matches $q$
in $a$ low bits and we want $d>a$ bits, take the least positive
residue of $qP^{-1}$ modulo $2^d$. If it equals one, no change is
needed. Otherwise write it as $1+2^j u$, with $a\le j<d$ and $u$ odd.
Choose a representative $u'\equiv u\bmod 2^{d-j}$. Whenever
\[
                          \lfloor G(d-j)\rfloor\le j-1,
\]
\eqref{eq:shift} gives an
exact packet for $1+2^j u'$. Replace $P$ by $P(1+2^j u')$.
This matches all $d$ bits while the product adds at most one unit of
excess. The correction is at most $2^{(H+1)d}$.

First take $d=\min(r,2a)$. Since $d-j\le a$, the integral excess
is at most $\lfloor a/4\rfloor\le j-1$. This gives representatives
with excess at most $\lceil\log r\rceil$. Starting afresh with these
representatives available, take $d=\min(r,a+2^{a-1})$.
Now $\lceil\log(d-j)\rceil\le a-1$, so the same construction works.
Before truncation $d-1\ge2^{a-1}$, giving $O(1+\ell(r))$ steps.
In either pass the successive endpoints at least double until the
last truncation, so their sum is at most $3r$. Each pass replaces
$H$ by $3(H+1)$, taking $2000$ to $6003$ and then $18012$.
All corrections in a pass use a common log-width $W(r)$.

\step{Bounded excess.}
Let $L=\ell(r)$ and take $J=\lceil C_1(1+L)\rceil+2<r$ for large
$r$, where $C_1(1+L)$ bounds the preceding excess for all moduli
through $2^r$. Match the first $J$ bits in blocks of at most
$\lfloor L/3\rfloor$ new bits. If $a$ bits agree, the next correction
can be taken literally as $1+2^a u$, with $0\le u<2^{\lfloor L/3\rfloor}$.
For $u>0$ use binary expansion for $u$ and then \eqref{eq:shift}.
This gives an exact factor at log-width at most $2\lfloor L/3\rfloor+3$.
Skip $u=0$. There are only $O(1)$ blocks, so the product has bounded
excess and size $2^{O(L)}$.

Match all remaining bits in one step with the preceding representatives.
Indeed any correction needed has $j\ge J$, so the input excess is
at most $j-1$. The product $b_0$ now satisfies
\[
        b_0\equiv q\pmod{2^r},\qquad b_0\le2^{20001r},
        \qquad b_0\in\cost(W(r),O(1)).
\]
The size bound follows from $2^{O(L)}2^{18013r}\le2^{20001r}$ for
large $r$. Bounded $r$ is again covered by exact representatives.

\step{Controlling prime divisors.}
Take $b=b_0+2^{r+j}$ with $j$ uniform on $1,\ldots,r$. This preserves
the residue, costs at most two extra bits of log-width by ordinary
insertion at the same excess, and gives $b\le2^{20002r}$. For an
odd prime $p$ write $o_p$ for the multiplicative order of $2$ modulo
$p$. The admissible $j$ for $p\mid b$ form at most one class modulo
$o_p$, so $\Pr(p\mid b)\le 1/r+1/o_p$.

There are $O(D^2)$ primes with $o_p\le D$, since all divide
$\prod_{h\le D}(2^h-1)$. Grouping orders up to $\sqrt P$ in dyadic
ranges and using $1/o_p<1/\sqrt P$ for the rest gives
$\sum_{P\le p<2P,\ p>2}1/o_p\ll\sqrt P$. Thus
$\sum_{p>2}p^{-0.65}/o_p$ converges. For $p\le r^2$ the $1/r$ term
contributes $O(r^{-0.3})$ in expectation. Larger primes contribute
at most $O(r)(r^2)^{-0.65}$ since $b$ has $O(r)$ prime divisors.
The expected sum is bounded, so some choice of $j$ proves the lemma.
\end{proof}

\section{Fourier estimates for one summand}\label{sec:fourier}

Let $A,B,C,D$ be independent samples from Lemma~\ref{lem:joint} at
scale $X$. Write
\[
 Z=AB(1+2CD),\qquad N=X^4,\qquad U_X(\theta)=\E\,\ee(\theta Z).
\]
We have $1\le Z\le 3N$, and the product rule and \eqref{eq:shift}
give log-width $W(\lfloor\log X\rfloor)$ and excess at most
$8\eps\log X+o(\log X)$. The form of $Z$ serves two purposes.
It is cheap to construct, and the identity $Z=AB+2(AC)(BD)$
gives cancellation near rational frequencies.

\subsection{Near a rational frequency}

\begin{lemma}\label{lem:major}
Suppose $(a,d)=1$, $d\ge1$, $\theta=a/d+\beta$ and
$L=1+N|\beta|$. If $d,L\le X^{0.01}$, then
\begin{equation}\label{eq:major}
                      |U_X(\theta)|\ll d^{-0.85}L^{-0.42}.
\end{equation}
\end{lemma}

\begin{proof}
Put $u=N\beta$. Group $A,C$ together and record
\[
        x=(A,AC)\bmod d,\qquad v=AC/X^2\in[1/144,1].
\]
For $B,D$ write $y=(B,BD)\bmod d$ and $w=BD/X^2$. Denote the
joint law of $x,v$ by the measures
$\mu_x(J)=\Pr((A,AC)\equiv x\bmod d,\ v\in J)$, and use $\nu_y$
for the second pair. Since $|\beta AB|\le L/X^2$, the expectation
$U_X(\theta)$ differs by $O(L/X^2)$ from
\begin{equation}\label{eq:tensor}
 \sum_{x,y\in(\Z/d\Z)^2}
 \ee\left(\frac{a(x_1y_1+2x_2y_2)}{d}\right)
 \iint \ee(2uvw)\,d\mu_x(v)\,d\nu_y(w).
\end{equation}

\step{Mass of a short interval.}
For fixed $x$, put $g=\gcd(x_1,d)$. The event $A\equiv x_1\bmod d$
has probability $O(d^{-0.97})$. Once $A$ is fixed, the congruence
$AC\equiv x_2\bmod d$ specifies at most one class for $C$ modulo
$d/g$. Restricting $v$ to an interval of length $1/L$ restricts
$\ln(C/X)$ to length at most $144/L$, since $v\ge1/144$.
Covering this last interval by at most $144$ intervals of length
$1/L$ and using \eqref{eq:joint} for $C$ gives
\[
     \sup_{|J|=1/L}\mu_x(J)\ll d^{-1.94}g^{0.97}L^{-0.97}.
\]
The extra gcd can be averaged because
\[
 \sum_x\mu_x(\R)\gcd(x_1,d)^{0.97}
 \le\sum_{h\mid d}h^{0.97}\Pr(h\mid A)\ll \mathrm d(d)
\]
by \eqref{eq:joint} with $L=1$. In particular
\begin{equation}\label{eq:mass}
 \sum_x\mu_x(\R)\sup_{|J|=1/L}\mu_x(J)
          \ll d^{-1.94}\mathrm d(d)L^{-0.97},
\end{equation}
and the same holds for $\nu$.

\step{Replacing the discrete measures by densities.}
Let $\rho$ be the uniform probability density on
$[-1/(100L),1/(100L)]$ and put
$h(t)=\int\rho(z)\ee(2utz)\,dz$. By symmetry and $|u|\le L$,
$h(t)$ is real and at least $1/2$ on $[-2,2]$. On that interval define
\[
             f_x=\frac{\rho*\mu_x}{h},\qquad
             k_y=\rho*(\nu_y/h)
\]
and set both functions to zero elsewhere. Here $*$ denotes convolution
and $\nu_y/h$ weights $d\nu_y(w)$ by $1/h(w)$. The convolutions
are supported inside $[-2,2]$. We have the exact identity
\[
 \iint\ee(2uvw) f_x(v)k_y(w)\,dv\,dw
       =\iint\ee(2uvw)\,d\mu_x(v)\,d\nu_y(w).
\]
Indeed integration in $w$ first produces the factor $h(v)$,
canceling the denominator of $f_x$. Integration in $v$ then produces
$h(w)$ at the original point of $\nu_y$, canceling its denominator.

The $L^1$ norm of $f_x$ is at most $2\mu_x(\R)$, and its supremum is
$O(L\sup_{|J|=1/L}\mu_x(J))$. The analogous bounds hold for $k_y$.
By \eqref{eq:mass},
\begin{equation}\label{eq:l2}
     \sum_x\|f_x\|_2^2+\sum_y\|k_y\|_2^2
             \ll d^{-1.94}\mathrm d(d)L^{0.03}.
\end{equation}

\step{Two Fourier transforms.}
The finite matrix in \eqref{eq:tensor} is the tensor product of two
unnormalized Fourier matrices, with the second frequency multiplied
by $2$. Its norm is $d\sqrt{\gcd(2,d)}\le\sqrt2\,d$ by orthogonality,
since each frequency in the second coordinate occurs at most twice.
On $[-2,2]$ the integral operator with kernel $\ee(2uvw)$ has norm
$O(L^{-1/2})$. For $|u|\le1$ this follows from Cauchy--Schwarz.
Otherwise extend the input by zero and use Plancherel, changing
variables from $v$ to $2uv$.

Applying the two bounds successively in \eqref{eq:tensor} and using
Cauchy--Schwarz and \eqref{eq:l2} gives
\[
 |U_X(\theta)|\ll d^{-0.94}\mathrm d(d)L^{-0.47}+L/X^2.
\]
Since $\mathrm d(d)\ll d^{0.09}$ and $d,L\le X^{0.01}$, this implies
\eqref{eq:major}.
\end{proof}

\subsection{Away from the rational frequencies}

Put $Q=X^{0.009}$. On the circle $\R/\Z$ take the arcs
\[
             |\theta-a/d|\le 2Q/N,\qquad
             1\le d\le Q,\quad (a,d)=1.
\]
Use each reduced fraction once, including $0/1$. The arcs are
disjoint for large $X$ because their centers are separated by at
least $Q^{-2}$. Write $\mathfrak m$ for their complement.

\begin{lemma}\label{lem:minor}
For sufficiently large $X$,
\[
   \sup_{\theta\in\mathfrak m}|U_X(\theta)|\ll X^{-0.004},
   \qquad \int_0^1 |U_X(\theta)|^2\,d\theta\le X^{-4+0.0007}.
\]
\end{lemma}

\begin{proof}
Write $Z=VW$ where $V=AB$ and $W=1+2CD$. Their probability vectors
$v,w$ are supported on $[1,H]$, with $H=\lceil3X^2\rceil$.
By \eqref{eq:global} and the divisor bound, their largest atoms
are at most $X^{-2+0.0003}$. Indeed a value of either variable
fixes the product of the two inputs, and there are $X^{o(1)}$ ways
to factor it. A second application gives
$\max_z\Pr(Z=z)\le X^{-4+0.0007}$, proving the integral estimate
by Parseval.

For $\theta\in\mathfrak m$, Dirichlet approximation with parameter
$\lfloor N/Q\rfloor$ gives a reduced $a/d$ with
\[
 Q<d\le N/Q,\qquad |\theta-a/d|\le d^{-2}.
\]
A smaller denominator would place $\theta$ in one of the arcs.
Cauchy--Schwarz in the first variable gives
\[
 |U_X(\theta)|^2\le\|v\|_2^2
       \sum_{n=1}^H\left|\sum_j w_j\ee(nj\theta)\right|^2.
\]
Expand the square and use $\sum_j w_jw_{j+h}\le\|w\|_2^2$.
The geometric sum bound yields
\[
 |U_X(\theta)|^2\ll\|v\|_2^2\|w\|_2^2
       \left(H+\sum_{h=1}^H\min(H,\|h\theta\|^{-1})\right),
\]
where $\|x\|$ denotes distance to the nearest integer. In blocks
of $\lfloor d/2\rfloor$ consecutive indices, the points $h\theta$
are separated by at least $1/(2d)$ modulo one by the approximation.
Ordering them by distance to zero bounds the parentheses by
$O((1+H/d)(H+d\log(2d)))$. Using the atom bounds and the range of
$d$ now gives $|U_X(\theta)|^2\ll X^{-0.0084}\log X$ as required.
\end{proof}

\section{Representing the prescribed integer}\label{sec:three}

\begin{proof}[Proof of Lemma~\ref{lem:three}]
Take $m,N,X,b$ as in the lemma, and put $X'=Xb^{-1/4}$.
Let $Z_1,Z_2,Z_3$ be independent copies of the variable constructed in
Section~\ref{sec:fourier} at scales $X,X,X'$ respectively. Then
\[
 S=Z_1+Z_2+bZ_3,\qquad 0<S\le9N,\qquad
 \Phi(\theta)=\E\,\ee(\theta S)=U_X(\theta)^2U_{X'}(b\theta).
\]
The choice of $X'$ ensures that $bZ_3$ is on the same scale as
$Z_1,Z_2$. Each $Z_i$ has the claimed cost since
$\log X'\le\log X\le\bits(m)$ and $X'\ge X^{0.99975}$.

We will choose an independent integer $K$ of bounded exact log-width
for which $\Pr(S+K=m)>0$. Write $\Psi(\theta)=\E\,\ee(\theta K)$.
By integrating the integer characters of the circle,
\begin{equation}\label{eq:invert}
 \Pr(S+K=m)=\int_{\R/\Z}\Phi(\theta)\Psi(\theta)\ee(-m\theta)\,d\theta .
\end{equation}
First we bound the contribution outside a fixed finite set of short
arcs, using only $|\Psi|\le1$.

\step{Uniform bounds for the discarded frequencies.}
On $\mathfrak m$ use Lemma~\ref{lem:minor} for one factor $U_X$ and
Cauchy--Schwarz for the remaining two. Since $b$ is a positive
integer, integration of $|U_{X'}(b\theta)|^2$ over one period gives
the same value as for $|U_{X'}(\theta)|^2$. Thus
\[
   \int_{\mathfrak m}|\Phi(\theta)|\,d\theta
     \ll X^{-0.004}X^{-2+0.00035}(X')^{-2+0.00035}
     \ll X^{-4-0.002}=o(N^{-1}),
\]
where the second estimate uses $X'\ge X^{0.99975}$.

On an arc centered at $a/d$, write $\theta=a/d+\beta$,
$u=N\beta$ and $g=\gcd(b,d)$. For the third factor the reduced
denominator is $d/g$ and $(X')^4|b\beta|=|u|$.
Since $1+2Q\le(X')^{0.01}$ for large $X$, Lemma~\ref{lem:major}
applies to all three factors. Thus
\[
             |\Phi(\theta)|\ll
               d^{-2.55}g^{0.85}(1+|u|)^{-1.26}.
\]
There are at most $d$ centers for a given denominator, and
$\mathrm d\theta=\mathrm du/N$ on each arc. The required uniform summability follows
from
\begin{align*}
 \sum_{d\ge1}d^{-1.50}\gcd(b,d)^{0.85}
 &\le \sum_{h\mid b}h^{-0.65}\sum_{l\ge1}l^{-1.50}\\
 &\ll \prod_{p\mid b}(1-p^{-0.65})^{-1}\ll_{C_0}1 .
\end{align*}
The first inequality follows by summing $h^{0.85}$ over common
divisors and writing $d=hl$. The last uses the hypothesis on
$\sum_{p\mid b}p^{-0.65}$. Counting centers leaves a power
$d^{-1.55}$, so for $d>M$ we can extract $M^{-0.05}$ before using
the displayed bound. Hence discarding the portions with
$d>M$ or $|u|>M$ costs at most
\[
              O_{C_0}\big(N^{-1}(M^{-0.05}+M^{-0.26})\big).
\]

\step{An integer correction of bounded log-width.}
Let $F$ be the sum of independent real uniform variables on $[1,34]$
and $[0,1]$. Its continuous density $f$ equals $c=1/33$ on $[2,34]$.
Its Fourier transform
$\widehat f(u)=\int_\R f(x)\ee(ux)\,dx$ is $O((1+|u|)^{-2})$ by
multiplying the two interval transforms. Since $16\le m/N<32$
and $0<S/N\le9$, Fourier inversion gives
\begin{equation}\label{eq:plateau}
 \int_\R\Phi(u/N)\widehat f(u)\ee(-um/N)\,du
            =\E f((m-S)/N)=c.
\end{equation}

With $C_0$ fixed, choose an integer $M$ sufficiently large that the discarded
frequencies in \eqref{eq:invert} contribute less than $c/(10N)$ for
all large $N$, and $\int_{|u|>M}|\widehat f(u)|\,du<c/10$.
For a fixed integer $j$ to be chosen, set
\[
            F_0=2^{-j}\lfloor 2^jF\rfloor,\qquad K=NF_0+J,
\]
where $J$ is uniform on $\{1,\ldots,M!\}$ and $F,J,S$ are independent.
Since $N$ is a power of two, $NF_0$ is an even integer once $N>2^j$.
The numerator $2^jF_0$ and $J$ range over fixed finite sets. We can
therefore construct the exact length $NF_0/2$ by doubling and then
insert it around $J$. This gives $K\in\cost(O(1),0)$.

For each retained $2\le d\le M$, the average of $\ee(aJ/d)$ is
zero because $d\mid M!$. Throughout the retained portion $|u|\le M$
of that arc, the average of $\ee(\theta J)$ is therefore $O_M(1/N)$.
Independence gives the same bound for $|\Psi(\theta)|$, so these
finitely many arcs contribute $O_M(N^{-2})$ altogether.

On the remaining arc at zero, for $|u|\le M$ we have
\[
             |\Psi(u/N)-\widehat f(u)|
               \le 2\pi M(2^{-j}+M!/N).
\]
Choose $j$ sufficiently large and then $N$ sufficiently large to
make the integrated error less than $c/(10N)$ in \eqref{eq:invert}.
By \eqref{eq:plateau} the retained central integral, after replacing
$\Psi(u/N)$ by $\widehat f(u)$, differs from $c/N$ by less than
$c/(10N)$. Combining the estimates yields
\[
                       \Pr(S+K=m)\ge c/(2N)>0 .
\]
A realization of this event supplies the required integers. This
proves Lemma~\ref{lem:three} and completes the argument in
Section~\ref{sec:short}.
\end{proof}

\subsection{Why three summands?}
One way to reduce the coefficient to $2$ would be to prove
Lemma~\ref{lem:three} with $m=Z_1+bZ_2+K$ under the same hypotheses
and with the same bounds. In \eqref{eq:identity} we would then have
\[
                   q=2^rZ_1+b(1+2^rZ_2)+2^rK.
\]
Only two terms would contribute to the leading coefficient, and
the passage to symmetric matrices would still cost three additional
doublings.

The difficulty with this approach already occurs for $b=1$.
On the minor arcs the third factor provides the saving over the
second moment. Near the rationals, using \eqref{eq:major} twice and
counting at most $d$ centers leaves the bound
$d^{-0.70}(1+|u|)^{-0.84}$ before integration in $u$ and summation
over $d$. The integral over $\R$ and the series over $d$ both
diverge. Thus the absolute value estimates in this section use
all three factors.

\section*{Acknowledgment of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in developing the
mathematical arguments, searching the literature, preparing the
manuscript and checking the proofs and finite examples.

\end{document}